\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[top=26mm,bottom=26mm,left=27mm,right=27mm,headheight=14pt]{geometry}
\usepackage{array,booktabs,longtable,ragged2e}
\usepackage{xcolor,fancyhdr,titlesec,needspace}
\definecolor{ink}{HTML}{163044}
\definecolor{accent}{HTML}{00625F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdftitle={Clocks, Iteration, and the Reconstruction of Arithmetic},
 pdfsubject={States, elapsed time, and the definability of iteration counts},
 pdfauthor={Etsuo Kato},pdfdisplaydoctitle=true,bookmarksopen=false]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{}{0pt}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{4pt}
\newcolumntype{P}[1]{>{\RaggedRight\hyphenpenalty=10000\arraybackslash}p{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Clocks, Iteration, and the\\[3pt]Reconstruction of Arithmetic\par}
\smallskip
{\large\itshape States, elapsed time, and the definability of iteration counts\par}
\medskip
{\large Etsuo Kato\par}
{\small\href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}\quad\textperiodcentered\quad 4 January 2027\par}
\end{center}
{\color{accent}\hrule height .7pt}
\medskip
\begingroup\small
\textbf{\color{ink}Abstract.}\enspace Repeated addition produces a multiple. Reversing the path by repeated subtraction can return the number of steps. These two observations of one trajectory motivate a reconstruction problem. Given a table of states with the arithmetic of its columns erased, can one recognize a unit step, compare arbitrary times, or add durations? For translated rows, a greatest common divisor governs the fixed shifts while a bounded sum condition governs longer comparisons. Projecting away the row witness can destroy addition even when the order survives. We connect these discrete results with the continuous freedom in Abel coordinates, the distinction between named and variable bases, and the information retained by partial operations. Recent tests by fixed parameters and by entropy measurements illustrate two further distinctions, between separation and definability, and between finite-dimensionality and growth.

\textbf{Keywords} — iteration table, successor, definability, arithmetic diameter, Abel equation, partial algebra, Lie growth.

\endgroup

\section{1. What is counted in a quotient?}\label{sec:1}

Starting at zero and adding three four times gives twelve. Starting at twelve and subtracting three until reaching zero takes four steps. The states occur in reverse order. The reported quantity changes from the last state to the length of the path. This is the measurement interpretation of division, sometimes called quotitive division. Its counterpart for multiplication by a fixed factor is the logarithm.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.29\linewidth-6.96pt\relax}P{\dimexpr 0.16\linewidth-3.84pt\relax}P{\dimexpr 0.22\linewidth-5.28pt\relax}P{\dimexpr 0.33\linewidth-7.92pt\relax}@{}}
\toprule
\textbf{\color{ink}One forward step} & \textbf{\color{ink}Starting state} & \textbf{\color{ink}State after $n$ steps} & \textbf{\color{ink}Time read from state $x$}\\ \midrule\endhead
$x\mapsto x+1$ & $a$ & $a+n$ & $x-a$\\[2pt]
$x\mapsto x+b$, $b>0$ & $0$ & $bn$ & $x/b$\\[2pt]
$x\mapsto bx$, $b>1$ & $1$ & $b^n$ & $\log_b x$\\[2pt]
$x\mapsto b^x$, $b>e^{1/e}$ & $1$ & $T_b(n)$ & $A_b(x)$ on this orbit\\[2pt]
\bottomrule\end{longtable}\endgroup

Section~\hyperref[sec:7]{7} specifies the tetration $T_b$ and its inverse reading $A_b$. The entries in the last column first apply to exact hits at nonnegative integer times. Subtracting three from fourteen never hits zero. A stopping convention such as “stop before the next result would be negative” returns a quotient and leaves a remainder. The value $14/3$ as a real time presupposes a continuation of the trajectory. Likewise $\log_b x$ need not be an integer count of divisions.

The inverse discussed here solves for the iteration index with the map and seed fixed. Taking a root with a fixed exponent solves a different inverse problem. Even for one recurrence the answers to three questions can differ. Can we invert the step? Can we recover the time of a visited state? Can we recognize which column follows which without prior knowledge of the step?

This survey follows the third question from discrete to continuous time. Sections~\hyperref[sec:6]{6}–\hyperref[sec:10]{10} revisit the ratio graph, the exclusion of a successor word, variable bases, the affine ambiguity of elapsed time and the boundary argument from \cite[Sections 2–5]{Overview} and \cite[Sections 3, 7–8 and 10–14]{Arithmetic}. We include short arguments so that the reader can compare what each observation determines. Sections~\hyperref[sec:4]{4}–\hyperref[sec:5]{5} focus on what is lost on deleting a witness, and Sections~\hyperref[sec:9]{9}–\hyperref[sec:11]{11} compare observations of speeds, coordinates and domains of definition.

\section{2. A table before it has a clock}\label{sec:2}

Let $\mathcal I$ be a nonempty set of row labels, $N=\mathbb N_0$ a set of time labels and $X$ a set of states. Initially they are disjoint sorts with equality. The only further symbol is
\[
R(a,t,x)\quad\Longleftrightarrow\quad T(a,t)=x.
\]

The indexing by natural numbers describes the intended model externally. A formula for successor may not use the symbols $0,1,+,<$ unless these have been supplied or defined. In a one-sorted version, explicitly indicated below, a state may itself be an index.

We use \emph{clock} in two related senses. A step $S(t)=t+1$ advances the time label. A reading $A(x)$ assigns a time to a state. The first is an operation on time. The second is a passage between domains. For an injective trajectory $x_t$ with a known seed, the graph $\{(x_t,t)\}$ is an inverse reading on the visited states. It can exist without a definable step.

\subsection{2.1 A permutation test}\label{sec:2.1}

Suppose each row is injective. For any permutation $\pi$ of $N$, $T^\pi(a,t)=T(a,\pi(t))$ can again be generated by row-dependent deterministic updates. Send $T^\pi(a,t)$ to $T^\pi(a,t+1)$ and fix unvisited points. Choose $T^\pi(a,0)$ as the seed. This uses arithmetic outside the structure. The relabeled and original tables are isomorphic through $\pi$ on time and identity on the other sorts.

If one formula defined standard successor throughout this class, every such isomorphism would respect successor. A transposition of two positive labels refutes this even if time zero is marked \cite[Propositions 2.1 and 2.2]{Table}. This is a failure of uniformity. To refute definability in a \emph{fixed} table one needs an obstruction in that table or an appropriate elementary extension \cite{Svenonius}. For a single bijective row, a permutation of time coupled with the corresponding permutation of the states is already an automorphism. For an application of this permutation criterion to the integers with successor, see \cite{SemenovSoprunov}.

\subsection{2.2 A reading with repeated states}\label{sec:2.2}

For a deterministic orbit, $x_t=x_u$ with $t<u$ implies $x_{t+k}=x_{u+k}$ for every $k\ge0$. On a cycle of least period $m$, a state determines time modulo $m$ after a phase has been chosen. No real-valued reading satisfying $A(f(x))=A(x)+1$ exists on the cycle, since iteration would give $A(x)=A(x)+m$. A reading in $\mathbb Z/m\mathbb Z$ is possible. This is the simplest instance where the output group of a proposed clock matters.

\section{3. Reconstructing the update}\label{sec:3}

If successor is definable on $N$, zero is the unique time outside its range. The seed in row $a$ is $T(a,0)$ and the observed update has graph
\[
W(a,x,y)\ \Longleftrightarrow\
\exists t\,\exists u\,[R(a,t,x)\land S(t,u)\land R(a,u,y)].
\]

Here $S(t,u)$ is the graph of the step. For a fixed row this is functional precisely when repeated occurrences of a state have the same next state. There is a common update on the visited union exactly when
\[
T(a,t)=T(b,u)\ \Longrightarrow\ T(a,t+1)=T(b,u+1)
\]

for every pair of presentations. These assertions follow by checking independence of the choice of witness \cite[Proposition 2.3]{Table}. Outside the visited union the table supplies no such prescription.

Conversely suppose a common update $f$ is given and rows are injective. In any row the equality $f(T(a,t))=T(a,u)$ is equivalent to $u=t+1$. If no individual row is injective but the joint column map $t\mapsto (T(a,t))_{a\in \mathcal I}$ is injective, require that equality for every row. This is one universal quantifier over row labels, irrespective of their number.

\subsection{3.1 Composition as a clock observation}\label{sec:3.1}

Suppose instead we are given evaluations of transformations $G_t$ on a state set and the external laws $G_0=\mathrm{id}$, $G_{t+u}=G_t\circ G_u$. If the representation is faithful, the formula
\[
\forall x\quad G_v(x)=G_t(G_u(x))
\]

defines $v=t+u$. In the additive monoid of nonnegative integers, zero is the identity and one is the unique nonzero element that is not a sum of two nonzero elements. This gives successor \cite[Theorem 3.1]{Table}. If instead $m$ is the least positive index with $G_m=\mathrm{id}$, the formula says $v\equiv t+u\pmod m$. Indeed, reduction modulo $m$ gives distinct powers up to $m-1$, since $G_1$ is invertible. Eventual periodicity alone would allow an initial segment of distinct transformations outside the cycle.

The assumption that the observer can compose maps is substantive. A list of values $G_t(x_0)$ at one point does not, in general, give access to $G_t(G_u(x_0))$ as an evaluation at a second input.

\section{4. A clock from unlabeled delays}\label{sec:4}

Let $H\subset N$ be an additive submonoid containing a positive integer. Observe only
\[
\Delta_H(x,y)\quad\Longleftrightarrow\quad y-x\in H.
\]

Write $d=\gcd(H\setminus\{0\})$. The relation records neither the amount of a delay nor a particular way of producing it.

\textbf{The delay theorem} \cite[Theorem 1.1]{Delays}. For fixed $H$, the observation is parameter-free interdefinable with ordinary order separately on the residue chains modulo $d$. Exactly the positive shifts divisible by $d$ are definable, even allowing finitely many parameters. In particular ordinary successor is available precisely when $d=1$.

\subsection{4.1 A proof by counting a bounded difference}\label{sec:4.1}

We give the argument for the positive reconstruction. The normalized monoid $L=H/d$ contains all sufficiently large integers. Indeed take $a>0$ in $L$. The residues of $L$ modulo $a$ form a subgroup since this is a finite group and the residue set is closed under addition and contains zero. The gcd condition gives every residue. Choose one representative in $L$ of each residue and add multiples of $a$. Write $g=|N\setminus L|$.

Let $C_x=\{z:\Delta_H(x,z)\}$. Two such cones meet precisely when $x,y$ lie on the same residue chain. On a common chain write $y=x+kd$ for an integer $k$. Then
\[
|C_x\setminus C_y|-|C_y\setminus C_x|=k.
\]

To verify this, truncate both cones at a sufficiently large common endpoint on the chain. Each has lost exactly $g$ of the positions from its starting point onward. The finite difference of their cardinalities is $k$, and the two tails agree. For $k\ge0$ the second difference has at most $g$ elements, and for $k<0$ the first does. Consequently the order can be tested by the finite disjunction, over $0\le j\le g$, that the second difference has exactly $j$ elements and the first at least $j$. Require also that the cones meet. Every count is bounded in the formula. The cover relation on a chain is now the shift by $d$.

Conversely, from chain order exclude the finitely many forward distances in $N\setminus L$, using the corresponding fixed powers of the cover relation. This recovers $\Delta_H$.

\subsection{4.2 Why the proof does not give a uniform formula}\label{sec:4.2}

For $H=\langle 2,3\rangle$ the only missing normalized distance is one. In particular the edge of the recovered clock is absent from the observation. For $H=\langle 2,m\rangle$ with $m\ge3$ odd, the optimal quantifier rank for successor in \cite[Theorem 8.1]{Delays} is
\[
\left\lceil\log_2((m+1)/2)\right\rceil .
\]

No formula of fixed rank works for every such $m$. Definability in each member, uniform definability and the cost of a definition are separate questions.

If $d>1$, naming a few points may distinguish the chains as sets. The observed chain orders still give no way to synchronize two unbounded positions in different chains. In a finite relational language of disjoint chains, a formula on a fixed assignment of variables to chains reduces to a finite Boolean combination of within-chain formulas. This follows by induction, splitting each existential quantifier over the finitely many chains and distributing conjunctions. For two variables on different chains the result is a finite union of rectangles. An infinite graph of a bijection between tails of two chains cannot have this form. This explains the nonmultiples excluded by the theorem.

\section{5. A common row changes the answer}\label{sec:5}

Suppose
\[
T(a,n)=f(n+h_a),\qquad f:N\to X\text{ injective},\qquad
0\in H=\{h_a:a\in \mathcal I\},\quad H\ne\{0\}.
\]

The offsets need not form a monoid. A zero-offset row is recognizable by containing every row range. Such a row reaches $f(0)$ and no positive-offset row does. Comparing against any such row defines
\[
L(a,n,m)\quad\Longleftrightarrow\quad m=n+h_a .
\]

In this display the right side is the external meaning of the equality of two observed states. The model has no primitive addition.

\subsection{5.1 Recovering one step}\label{sec:5.1}

For fixed $h$ occurring as an offset, select rows whose translation range omits exactly $h$ times. This defines the shift by $h$ without naming a row. Some finite selection of offsets has gcd $d=\gcd H$. Bézout gives $d=p-q$ where $p,q$ are sums of finitely many selected offsets, repetitions allowed. Comparing the fixed compositions $x+p=y+q$ recovers the shift by $d$.

If $d>1$, permuting residue chains at equal depth, and applying the induced permutation to $f(N)$, preserves all labeled shifts. For $d\nmid k$, let $\sigma$ exchange the chains of zero and $k$ at equal depth. Then $\sigma(k)<k<\sigma(0)+k$, so the shift by $k$ is not preserved. This proves the fixed-shift criterion \cite[Theorem 5.1]{Table}.

\subsection{5.2 Comparing arbitrary times}\label{sec:5.2}

A finite formula can compose a fixed number of offsets. It cannot simply request as many compositions as a given input requires. Put
\[
D_\ell=\{h_1+\cdots+h_\ell-h'_1-\cdots-h'_\ell:
h_i,h'_i\in H\}.
\]

Since zero belongs to $H$, padding does not matter. The condition $D_\ell=d\mathbb Z$ for some fixed $\ell$ is equivalent to finite arithmetic diameter of the normalized positive offsets, in the terminology of \cite{Nathanson}. It says that every integer is a signed sum of uniformly bounded length from the normalized set.

The bounded-difference and parameter theorems of \cite[Theorems 5.1, 5.2 and 5.4]{Table} give the following classification.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.61\linewidth-4.88pt\relax}P{\dimexpr 0.39\linewidth-3.12pt\relax}@{}}
\toprule
\textbf{\color{ink}Target in the full table} & \textbf{\color{ink}Criterion}\\ \midrule\endhead
Shift by fixed $k>0$, without parameters & $d\mid k$\\[2pt]
Order within residue chains, with or without finitely many parameters & Finite normalized arithmetic diameter\\[2pt]
Ordinary order or addition with finitely many parameters & Finite normalized arithmetic diameter\\[2pt]
For $d>1$, shift by fixed $k$ with $d\nmid k$, with finitely many parameters & Finite normalized arithmetic diameter\\[2pt]
Minimum parameter count for each of successor, order and addition when the diameter is finite & $d-1$, attainable with time parameters alone\\[2pt]
\bottomrule\end{longtable}\endgroup

A pair of unmarked chains can be exchanged if fewer than $d-1$ chains are marked. These exchanges fix every row label, so row parameters mark no chain. This supplies the parameter lower bound. The upper bound uses the ability to compare the same displacement at two origins. Necessity of the diameter condition for chain order is the deeper part of the result. It uses indistinguishable widely separated positions in an elementary extension, beyond a search for automorphisms of the standard model.

A related result starts with addition already available. For $A\subseteq\mathbb N$, if $(\mathbb Z,+,A)$ does not define order, then every fixed finite sumset $A+\cdots+A$ has lower asymptotic density zero \cite[Theorem D(a)]{Conant}. In our table the observer must recover addition, and the criterion involves signed sums covering a subgroup.

\subsection{5.3 The observation lost by projection}\label{sec:5.3}

With a row label available we have
\[
E(x,y,u,v)\iff\exists a\,(L(a,x,y)\land L(a,u,v)).
\]

Projection gives only $\Delta(x,y)\iff\exists a\,L(a,x,y)$. The independent tests $\Delta(x,y)$ and $\Delta(u,v)$ may use different rows. The elimination theorem of \cite[Theorem 6.1]{Table} shows that $E$ and the predicates saying at least $j$ rows witness a given pair, for each fixed $j$, describe all parameter-free induced relations on time.

Take exactly one row of each offset in $N$. Then $\Delta$ is just ordinary order. In the full table zero is definable and $E(0,y,x,z)$ says $z=x+y$. Order alone does not define addition, even with finitely many parameters \cite[Theorem 6.1]{Delays}. Thus the full table and its projection can agree on every pairwise test and differ on arithmetic.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.18\linewidth-1.44pt\relax}P{\dimexpr 0.82\linewidth-6.56pt\relax}@{}}
\toprule
\textbf{\color{ink}Offsets} & \textbf{\color{ink}What the full table shows}\\ \midrule\endhead
$\{0,2,3\}$ & Successor is definable, order is not, even with finitely many parameters\\[2pt]
$N$ & Order and addition are parameter-free definable\\[2pt]
$2N$ & The step two is parameter-free, and one parameter suffices for successor, order and addition\\[2pt]
\bottomrule\end{longtable}\endgroup

In the first row the set of offsets is finite, so no bounded signed sum covers all integers. Replacing that set by the monoid it generates changes the experiment. In the third row projection leaves only two separate orders, and even finitely many parameters do not recover successor.

\section{6. When states can become indices}\label{sec:6}

The expression $T(a,T(b,n))$ is generally ill-typed in a three-sorted table. On one positive domain it may be meaningful. A particularly direct instance occurs for the full graph of positive real exponentiation. For $m,n,k>0$,
\[
k=mn\quad\Longleftrightarrow\quad
\forall a>0\quad (a^m)^n=a^k .
\]

The forward direction is the exponential law. For the converse any $a\ne1$ distinguishes exponents. The universal quantifier needs no distinguished base. All inequalities in the quantifier here describe the domain, so one need not have defined order beforehand.

For the pure ratio graph on the positive line, one is the diagonal output and multiplication can be read by reversing a division query. Yet the power maps $x\mapsto x^c$ for $c>0$, $c\ne1$ preserve division and move two while fixing one. If successor is added, ordinary addition follows from $x+y=yS(x/y)$. The one-sorted calculations in \cite{Ratios} explain how modified ratio tables can encode more than the pure ratio graph.

\subsection{6.1 A comparison with affine actions}\label{sec:6.1}

The affine evaluation language of \cite[Theorem 2.1 and Corollary 2.2]{Affine} uses every intercept, slopes in a set $A\subset\mathbb R^\times$ containing one, and marked zero and one. Its multiplication criterion asks for a single rational expression of finite arity in allowed slopes whose defined values exhaust $\mathbb R$. Under the analytic-set hypotheses of that paper, generating the real field suffices. In general, triviality of the marked automorphism group can coexist with failure to define order.

The analogy with arithmetic diameter concerns bounded expression length. A different finite expression for each number does not directly provide a formula with uniformly many variables. The operations allowed in the two theorems differ, so neither criterion is a consequence of the other.

\section{7. A named base and a base variable}\label{sec:7}

For $b>\eta=e^{1/e}$ let $T_b$ denote the normalized real Kneser tetration \cite{Kneser,Abel}. For a holomorphic uniqueness criterion and its application to Kneser’s solution for the exponential map, see \cite{TrappmannKouznetsov}. On positive heights it satisfies
\[
T_b(t+1)=b^{T_b(t)},\qquad T_b(1)=b.
\]

Compare the pure collection of individually named graphs on the positive line with one predicate $P_B(b,t,x)$ asserting $b\in B$ and $T_b(t)=x$. If $B$ is finite, the latter can be replaced by a finite disjunction using the listed bases as parameters. For infinite $B$, a single quantifier over bases can have an effect unavailable to a formula using finitely many graph symbols.

\subsection{7.1 Excluding a successor word}\label{sec:7.1}

For classical background on first-order recovery of arithmetic see \cite{Robinson}. The logical argument of \cite[Theorem 2 and Proposition 6]{Named} reduces the successor problem in the named setting to words built from the maps and their partial inverses. The combined result \cite[Corollary 1.2]{Free} excludes successor even with arbitrary unary predicates and parameters. We recall the conjugacy argument of \cite[Theorem 10.2]{Arithmetic} in the free group of germs at infinity generated by the maps $T_b$ for all admissible bases $b$. Freeness is the input from \cite[Theorem 1.1]{Free}.

Suppose a word $w$ acted eventually by $x\mapsto x+1$. Choose any two admissible bases $b<c$, whether or not they occur in $w$, and write $A_b=T_b^{-1}$ and $A_c=T_c^{-1}$. The recurrence makes $T_bwA_b$ and $T_cwA_c$ act by $b^x$ and $c^x$. Hence
\[
M=(T_bwA_b)^{-1}(T_cwA_c)
\]

acts by $x\mapsto(\log_b c)x$. The conjugate $MwM^{-1}$ translates by $\log_b c>1$ and commutes with $w$. In a free group, a conjugate commuting with a nontrivial element must equal it or its inverse. One proof uses the common axis in the Cayley tree. A commuting element preserves the axis and its orientation. Conjugacy fixes translation length, and the group acts freely on vertices. Equal lengths therefore leave just the two orientations relative to the first translation. Neither is possible for the two numerical translations above.

The free-group theorem alone would not exclude an external translation. The recurrence turns that hypothetical translation into the conflicting conjugacy relation.

\subsection{7.2 Reconstructing a unit in the variable-base language}\label{sec:7.2}

In the full variable-base case \cite[Theorem F]{Abel} and \cite[Theorem B]{Integers} give positive arithmetic and the positive integers. The restricted-base treatment in \cite[Theorem 12.3 and Corollary 13.3]{Arithmetic} extends the recovery to base sets dense on a final interval, with uniform parameter-free definitions. The substantive point is to recover the numerical coordinate of the original variables. A copy of arithmetic on a definable subset does not yet justify applying its successor to every height.

Once the actual successor is available, the formula
\[
\exists t\,\exists u\,[P_B(b,t,x)\land S(t,u)\land P_B(b,u,y)]
\]

gives $y=b^x$ on the observed range for the given base. This is precisely Section~\hyperref[sec:3]{3}'s update formula. Extending the range and recovering arithmetic from the original ternary data require the additional analytic arguments in those sources.

\section{8. From integer counts to elapsed real time}\label{sec:8}

Order on $\mathbb N_0$ defines the next element by the absence of a point strictly in between. Order on the reals has no such neighbor. A convention $t\mapsto t+1$ is now a unit translation. We retain the term successor for this designated map when discussing the preceding literature.

Let $f:I\to I$ and let $A:I\to J$ be an increasing homeomorphism of intervals with $A(f(x))=A(x)+1$. The reading $A$ defines elapsed time
\[
D_A(x,y)=A(y)-A(x).
\]

Then $D_A(x,y)+D_A(y,z)=D_A(x,z)$ and $D_A(x,f(x))=1$. The first identity is the additive Sincov equation \cite{Gronau}. Conversely a real table satisfying it has the representation $D(x,y)=A(y)-A(x)$ with $A(y)=D(o,y)$ for any fixed $o$. The second equation then yields Abel’s equation. Injectivity, monotonicity and continuity are separate requirements for a global inverse reading.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.43\linewidth-6.88pt\relax}P{\dimexpr 0.21\linewidth-3.36pt\relax}P{\dimexpr 0.36\linewidth-5.76pt\relax}@{}}
\toprule
\textbf{\color{ink}Step} & \textbf{\color{ink}One choice of reading} & \textbf{\color{ink}Time from $x$ to $y$}\\ \midrule\endhead
$x\mapsto x+b$ & $x/b$ & $(y-x)/b$\\[2pt]
$x\mapsto bx$ on the positive line & $\log_b x$ & $\log_b(y/x)$\\[2pt]
$x\mapsto b^x$ in the Abel setting & $A_b(x)$ & $A_b(y)-A_b(x)$\\[2pt]
\bottomrule\end{longtable}\endgroup

Take $b>0$ in the first row and $b>1$ in the second. The third uses the chosen coordinates of Section~\hyperref[sec:7]{7}. The raw multiplier $y/x$ composes by multiplication. Choosing the factor $b$ as one step turns it into an additive time. This conversion depends on the unit.

\subsection{8.1 How many observations fix a reading?}\label{sec:8.1}

If two readings agree on all numerical differences they differ by a constant. Suppose instead that the observer knows only which pairs of differences agree. For continuous increasing readings, $F=B\circ A^{-1}$ preserves midpoints because equal halves of an interval are recognized. Repeated bisection and continuity imply $F(t)=ct+d$ with $c>0$. A shared numerical unit fixes $c=1$ and a common origin fixes $d=0$. This is the interval case of the uniqueness of a difference scale in measurement theory \cite[Chapter 4]{Measurement}.

A single step relation is much weaker. The freedom in solving Abel’s equation \cite{Iteration} is visible in the transition between two readings of the same step, which obeys $F(t+1)=F(t)+1$. The function
\[
F(t)=t+\epsilon\sin(2\pi t),\qquad 0<2\pi|\epsilon|<1,
\]

is strictly increasing and fixes every integer. Yet $F(1/2)\ne2F(1/4)$. A common step and origin therefore leave room to disagree on addition of fractional times. For the exponential step itself, Walker constructed a $C^\infty$ reading satisfying $G(e^x)=G(x)+1$ \cite{Walker}. The failure of real analyticity proved in \cite[Theorem E]{Integers} distinguishes it from the Kneser reading.

If two positive increments $a,b$ with irrational ratio are preserved on the whole line, then $F(t)-t$ is invariant under the dense group $a\mathbb Z+b\mathbb Z$. Continuity forces a constant. This elementary observation explains why the number and arithmetic relationship of tested shifts can matter. It assumes both translations have already been expressed in a common coordinate. In the language of simultaneous Abel equations \cite{Simultaneous}, the two translations prescribe two increments for the same unknown function.

\subsection{8.2 Going back to states}\label{sec:8.2}

On its natural domain put $\Phi_s(x)=A^{-1}(A(x)+s)$. Then $\Phi_1=f$ and $\Phi_s\Phi_t=\Phi_{s+t}$ wherever the indicated steps are defined. Real interpolation is the choice of all these maps. On a right ray some negative times take a state outside the allowed interval. Forgetting this domain restriction can turn a family of partial maps into an unjustified claim of a global group action.

\section{9. What a fractional clock does to speed}\label{sec:9}

Let $K(x,t)$ be a smooth tetration interpolation near positive integer heights, with $x>1$ the base. Put $T_n(x)=K(x,n)$ and $v(x)=\partial_tK(x,1)$. We call the interpolation nondegenerate when $v$ is nowhere zero on the base interval. For Kneser interpolation we restrict to $x>\eta$. To measure a height perturbation in units of the base, differentiate
\[
T_n^{-1}(K(x,n+\epsilon))
\]

at zero. The vector field is $X_n=u_n\partial_x$ with $u_n=\partial_tK(x,n)/T_n'(x)$. The inverse derivative matters. The recurrence gives
\[
u_n=vw_n,\qquad w_1=1,\qquad
w_{n+1}=w_n\frac{T_n'\log x}{T_n/x+T_n'\log x}.
\]

The tower determines the ratios. Changing the reading to $h_x\circ A_x$ with $h_x(t+1)=h_x(t)+1$ and $h_x(0)=0$ divides every integer speed at base $x$ by $h_x'(0)$, assuming positive derivatives. This factor can vary with the base. In particular
\[
[X_i,X_j]=v^2(w_iw_j'-w_jw_i')\partial_x
\]

retains the factor even though the terms involving its first derivative cancel.

\subsection{9.1 Dimension, exceptional heights and growth}\label{sec:9.1}

The integer-height classification \cite[Theorems 1, 4 and 5]{Pairs} gives at most one exceptional pair (two distinct heights generating a finite-dimensional Lie algebra) for a nondegenerate smooth interpolation in its class. Every three distinct positive integer heights therefore generate an infinite-dimensional Lie algebra. The normalized Kneser derivative meets a growth condition excluding every exceptional integer pair. The simultaneous relation problem for the associated spaces is treated in \cite[Theorems A and B]{Relations}. For the analytic normalization see \cite[Section 2]{Rigidity}. The phase law is described in \cite[Theorem 6.6]{Rigidity}, and \cite[Section 7.1]{Rigidity} relates its endpoint density to $v$.

For Kneser tetration at real heights $t>-2$ call a height regular if the base derivative is not identically zero. On common intervals where the denominators are nonzero, \cite[Theorem 1.1]{Heights} identifies the regular heights as all except $-1,0$. For fixed regular $s$, the partners generating a finite-dimensional algebra with $s$ form a locally finite set including $s$. Counts are uniformly bounded on compact height rectangles. This is not an exclusion of all off-diagonal pairs. Whether any distinct regular real pair is exceptional remains open in \cite[Theorem 1.1]{Heights}.

For a finite set $S$ of at least two positive integer heights, let $g_S(r)$ be the dimension spanned by Lie words of bracket length at most $r$, counting each generator as one letter. Under the smooth interpolation hypotheses of \cite[Theorem 1.1]{Growth} with nowhere-zero real analytic $v$, the same alternative holds for every such $S$.

\begin{itemize}
\item If $v$ is differentially algebraic in the base, $g_S(r)$ is polynomially bounded.
\item Otherwise $\log g_S(r)=\pi\sqrt{2r/3}+O_S(\log r)$ as $r\to\infty$.
\end{itemize}

Here differential algebraicity means a nonzero polynomial relation among finitely many successive derivatives, including the function, over $\mathbb R(x)$.

For a generic pair of vector fields on the line, the dimensions $a_n$ of the homogeneous components satisfy $\log a_n\sim\pi\sqrt{2n/3}$ \cite[p. 19]{KK} and \cite[p. 151]{KKM}. The same leading term holds for the cumulative dimensions because
\[
a_r\le\sum_{n=1}^r a_n\le r\max_{1\le n\le r}a_n.
\]

Indeed, the maximum has the same leading logarithmic asymptotic by the eventual upper bound on $\log a_n$, and $\log r=o(\sqrt r)$. This comparison alone gives no logarithmic remainder estimate. For generic tuples in dimension $m$ with at least $m+1$ fields, \cite[Theorem 1]{MolevGrowth} gives the growth exponent $m/(m+1)$, hence $1/2$ on the line. Kirillov and Kontsevich conjectured the formula for the dimensions of the bihomogeneous components, and Molev proved it \cite{MolevFormula}.

In the second case of the dichotomy each pair has the generic filtered dimensions. What \cite[Theorem 1.1 and Proposition 4.2]{Growth} establishes for the height fields is that $v$ decides the alternative simultaneously for every $S$. Three or more heights satisfy additional relations even in the second case. The alternative for the Kneser derivative remains undecided. An infinite-dimensional Lie algebra can have polynomially bounded growth, so the integer-pair theorem cannot settle it.

\subsection{9.2 What an observer can infer from entropy}\label{sec:9.2}

The experiment of \cite[Theorem 1.1]{Probes} observes a sum of relative entropies of known densities transformed by a relative map $B^{-1}\circ A$. It uses a fixed open window, records the remaining probability in an extra outcome, and allows small real control parameters, composition and inversion. The ratio of two positive densities on an interval supplies a local coordinate where its derivative does not vanish. More generally rank $d$ of the differential of $x\mapsto(\log(\rho_i(x)/\rho_0(x)))_{i=1}^m$ at some point of the window gives a separating second variation in the analytic setting, with $d+1$ channels necessary and sufficient in dimension $d$.

For two analytic vector fields $X,Y$ on a connected interval and a probe family satisfying this rank condition, let $Z=[X,Y]$. Using commutator paths as in \cite{Flows} and \cite[Corollary 5.1]{Probes}, exact mixed coefficients through total order six give the Gram matrix, for the inner product induced by the second variation of the observed entropy sum, of the five fields
\[
X,\quad Y,\quad Z,\quad [X,Z],\quad [Y,Z].
\]

If the first two are dependent the algebra has dimension at most one. If the first three span at most two dimensions and the generators are independent, their span is closed. Otherwise the first three are independent. Rank three of the full list means the remaining brackets lie in their span, which again gives closure. Thus rank at most three suffices for finite dimensionality.

For finite sets of polynomial vector fields in one variable with rational coefficients, \cite[Theorem 3]{Lyakhov} proves that finite dimensionality is equivalent to $\dim L_3\le 3$, where $L_j$ is the span of all Lie words of length at most $j$. The index is sharp. For $X=\partial_x$ and $Y=x^3\partial_x$, the five fields above have coefficients $1,x^3,3x^2,6x,-3x^4$, so $\dim L_2=3$ but $\dim L_3=5$.

For our analytic pair, the necessity of the rank condition follows from \cite[Lemma 2]{Lyakhov}. Over any field of characteristic zero, every finite-dimensional Lie subalgebra of formal vector fields in one variable has dimension at most three. Taylor expansion at an interior point preserves brackets and is injective on analytic fields on a connected interval. The same bound therefore holds here.

A bracket of length $k$ first enters its commutator path at order $k$. Pairing two such leading terms of lengths $k$ and $\ell$ uses total order $k+\ell$, hence at most six. For the fixed symmetric affine probe design of \cite[Theorem 6.1]{Probes}, data through order five do not suffice. This lower bound concerns that design.

The one-dimensional bound is classical \cite[Example 1.3]{Draisma}. For a direct analytic proof, we recall the vanishing-order argument of \cite[Appendix A]{Pairs} and \cite[Lemma 3.1]{Heights}. Restrict a finite-dimensional algebra of analytic fields to an interval on which one nonzero field can be straightened to $\partial_s$. Restriction is injective by analytic continuation. The coefficient space is stable under differentiation. At a fixed point a nonzero coefficient has bounded vanishing order in this finite-dimensional space, since the descending kernels of the jets have zero intersection. If the maximum order $k$ exceeded two, a coefficient $f$ of that order and its derivative would have bracket coefficient $ff''-(f')^2$ of order $2k-2>k$. This contradiction makes the two-jet map injective and bounds dimension by three.

This rank test concerns exact decisions at a fixed pair. It does not bound the smallest nonzero eigenvalue under noise. Nor does a rank test through order six determine the asymptotic growth in Section~\hyperref[sec:9.1]{9.1}. The full observation table in \cite{Probes} gives all filtered dimensions through higher ordered words.

\section{10. What can be recovered by comparing two clocks?}\label{sec:10}

With two distinct exponential bases above $\eta$, the simultaneous difference-preservation theorem \cite[Theorem 11]{Differences} forces a nonconstant self-map of $(1,\infty)$ preserving the two indicated equalities of elapsed times into their target counterparts to fix both base labels and every point. Only forward preservation of equalities is required. This is rigidity of maps respecting two observations on the same states.

In the coordinate-transition problem the underlying states have disappeared. Write $E_r(x)=e^x-r$ with distinct parameters $p,q$. On a common invariant right ray let $A,B$ satisfy $A E_p=A+1$ and $B E_q=B+1$, with compositions understood. Put $X=B^{-1}$ and $H=A\circ X$. Only $H$, order and time addition are supplied.

The positive-derivative $C^2$ results \cite[Theorem 5.1]{Unit} and \cite[Theorems 2 and 7]{Field} recover the time unit without parameters and interpret a real exponential field in which the ordered parameters are recoverable. The translation
\[
\tau(t)=H^{-1}(H(t-1)+1)
\]

obeys $X(\tau(t))=X(t)+q-p$ on a tail. Indeed $X(\tau(t))=E_p(X(t-1))$ and $X(t)=E_q(X(t-1))$. This is an exact identity in the external coordinate. It does not provide a definition of $X$.

Suppose the two readings have positive derivatives and extend real analytically across the finite endpoint of their common invariant right ray. Under these hypotheses \cite[Theorem 1.1]{Boundary} rules out ordinary multiplication on the time line, even with parameters. This answers the question posed in \cite{Unit} and \cite{Field} negatively for these analytic pairs. Even after adjoining restricted analytic functions and all relations on integer tuples, unary boundaries have uniformly finite derived rank in each definable family. Multiplication would define the dense countable set of rational times by integer quotients. Its boundary is the whole line and stays so after every finite number of derived-set operations.

The \emph{limiting drift} is the continuous one-periodic function $P$ such that $H(t)-t=P(t)+o(1)$ as $t\to\infty$. For $C^2$ coordinates with positive derivatives and $p\ne q$, existence follows from \cite[Lemma 3.1]{Unit}. It is unique, since $P(u)=\lim_{n\to\infty}(H(n+u)-n-u)$ along integer $n$. For $C^2$ pairs with positive derivatives and nonconstant limiting drift, \cite[Theorems 2.2, 3.1 and 4.1]{Blocks} gives tests equivalent to definability of time multiplication. For the analytic pairs above with $p\ne q$, the drift is nowhere real analytic \cite[Theorem 6.6]{Integers}, hence nonconstant. The tests therefore apply. Since \cite[Theorem 1.1]{Boundary} excludes time multiplication, none of the equivalent conditions holds. The transitions of suitable smooth readings do define multiplication \cite[Proposition 5.2]{Boundary}, \cite[Proposition 12.3]{Blocks} and \cite[Section 13]{Transitions}.

One might try to assign the field number $n$ to the time integer $n$ and use field arithmetic there. Writing identical symbols in the two domains silently supplies the very correspondence that has to be justified. Section~\hyperref[sec:5]{5}'s distinction between knowing a delay and sharing a witness has a continuous analogue here, although the theorems use different methods.

\section{11. What can a clock forget?}\label{sec:11}

A quotient of additive time by a subgroup $\Lambda$ forgets which representative of $t+\Lambda$ occurred. Translation by a fixed amount descends to the quotient. An arbitrary coordinate change $F$ descends from this quotient to another quotient by $M$ if and only if
\[
s-t\in \Lambda\quad\Longrightarrow\quad F(s)-F(t)\in M .
\]

For a tail comparison impose this condition on all sufficiently late $s,t$. It is a statement about exact membership, even if $M$ is dense.

\subsection{11.1 Exact and asymptotic comparisons}\label{sec:11.1}

For distinct bases $b,c>\eta$, take continuous increasing normalized Abel homeomorphisms $A_b,A_c:[1,\infty)\to[0,\infty)$ and $F=A_c\circ A_b^{-1}$. The exact quotient result \cite[Theorem 2.1]{Quotients} forces $M=\mathbb R$ if $\Lambda$ contains a nonzero increment and the implication above holds on a tail. Thus identifying one source difference can make every target time equivalent.

To see the mechanism, fix $0\ne h\in \Lambda$. The function $t\mapsto F(t+h)-F(t)$ is continuous on a tail. If it is nonconstant there, its image contains an interval in $M$. Differences of that interval include a neighborhood of zero and hence generate the entire line. The nontrivial dynamical input is exclusion of an eventually constant increment under these hypotheses. Continuity alone would not do this for a general transition.

For asymptotic comparison \cite{Quotients} asks instead about a specified real $k$ and the error
\[
\epsilon(h,k)=\lim_{R\to\infty}\sup_{t\ge R}|F(t+h)-F(t)-k|.
\]

By \cite[Lemma 3.1]{Quotients}, $F(t)=t+P(t)+o(1)$ for a continuous one-periodic $P$. Thus for each $0\le\theta<1$ we have
\[
P(\theta)=\lim_{n\to\infty}\bigl(F(n+\theta)-n-\theta\bigr),
\]

where $n$ runs through the integers. This limit uses only the height transition. It does not require $n$ successive real logarithms of the tower value.

For regular branches, Justus writes this transition as $F_{c,b}$, with outer Abel base $c$ and inner tower base $b$ \cite[Definition 2.1]{Justus}. His phase law is stated under a real logarithmic channel assumption and a uniform growth estimate for the iterated logarithms \cite[Hypotheses 2.2 and 2.4]{Justus}. When these hypotheses hold for the full chain and the branches agree, \cite[Theorem 5.7 and Lemma 5.8]{Justus} gives
\[
P(\theta)=\Phi_{c,b}(\theta)=\mu_{c,b}+P_{c,b}(\theta).
\]

Our $P$ includes the mean $\mu_{c,b}$, whereas $P_{c,b}$ is centered. The mean cancels in $P(u+h)-P(u)$.

The full chain can fail. For $(c,b)=(10,2)$, for example, four successive base-ten logarithms of $T_2(5)=2^{65536}$ give a negative value, so the fifth is undefined over the reals. For regular branches with bases above $\eta$, Justus obtains the growth and positivity estimates by stopping at a fixed level $J_0$ \cite[Remark 2.6, Lemmas D.1–D.2 and Corollary D.3]{Justus}. The stopped residual is
\[
A_c\!\left((\log_c)^{\circ(n-J_0)}(T_b(n+\theta))\right)-J_0-\theta.
\]

Each logarithm removes one unit of Abel time, so this expression equals $F(n+\theta)-n-\theta$ wherever the stopped chain stays in the Abel domain. It agrees with the full calculation when both exist. Justus also describes how to shift the limiting coordinates when the unshifted tower value is unavailable \cite[Lemma D.4]{Justus}.

For the continuous Abel homeomorphisms at the start of this section, \cite[Lemma 3.1 and Theorem 4.1]{Quotients} give the shift error $\max_{0\le u\le1}|h-k+P(u+h)-P(u)|$. The upper bound follows by uniform tail control of the two remainders. Evaluating along $n+u$ gives the lower bound. In particular integer $h$ has zero error at $k=h$. An asymptotically exact step can coexist with collapse of every nontrivial exact source quotient.

\subsection{11.2 Domains of definition as observations}\label{sec:11.2}

For a partial operation a strong congruence preserves definedness on equivalent inputs and preserves equivalence of defined outputs. A weak congruence requires compatibility of outputs when both evaluations exist. The gap matters when a value can return as a parameter in a later step. For the terminology of partial algebras see \cite{Burmeister} and \cite{Kracht}.

For the positive-height Kneser operation with domain $(\eta,\infty)\times(0,\infty)$, a test may fix a base $b$ and use $L_b(x)=T_b(x)$, or fix a height $s>0$ and use $F_s(w)=T_w(s)$ only at $w>\eta$. A chain succeeds if each operation can be applied. A pair is separated if exactly one input succeeds. Equivalent points for a strong congruence must agree on every such test, by induction on the length.

Positive real exponentiation is total, so the two notions coincide. It has exactly six congruences \cite[Proposition 5.1]{Congruences}. For tetration, \cite[Corollary 4.1]{Congruences} proves that equality is the only strong congruence in the Kneser setting above. With parameters chosen for each pair, three applications suffice for separation and two do not suffice in general \cite[Theorem 4.3 and Corollary 4.4]{Congruences}.

To see why two can fail, take $1<x<y\le\eta$. Any first $F_s$ fails at both points. Any first $L_b$ sends them to $x',y'$ with $\eta<b<x'<y'$, so either kind of second operation succeeds at both.

For the same pair, we now choose the first base as in \cite[Theorem 4.3]{Congruences}. We use strict increase in height and make no monotonicity assumption on the base at fractional heights. For $w>\eta$ put $q(w)=A_w(\eta)$. Since $T_w(0)=1<\eta<T_w(1)=w$, we have $0<q(w)<1$. The function $q$ is continuous and tends to zero as $w\to\infty$ \cite[Theorems D and E]{Abel}.

Fix $b_0>\eta$ and let $a=T_{b_0}(x)$. The set
\[
\{w\ge a:q(w)\ge q(a)\}
\]

contains $a$, is closed by continuity and is bounded because $q(a)>0$ and $q(w)\to0$. Let $u$ be its largest element. The continuous function $b\mapsto T_b(x)$ starts at $a$ for $b=b_0$ and is unbounded since $x>1$ gives $T_b(x)>b$. The intermediate value theorem therefore supplies $b\ge b_0$ with $T_b(x)=u$. Now $v=T_b(y)>u$, so maximality gives $q(v)<q(a)\le q(u)$.

Choose $q(v)<s<q(u)$. After $L_b$ the two states are $u,v$, and after $F_s$ they satisfy
\[
T_u(s)<T_u(q(u))=\eta=T_v(q(v))<T_v(s).
\]

Thus the last operation $F_1$ is defined only on the branch starting at $y$.

For a wider class of partial operations \cite[Theorem 5.1]{Weak} shows how weak congruence generation changes when the dependence on the base jumps. One discontinuity can require countably many updates. Such propagation concerns closure of an equivalence relation, distinct from applying a word to a single input.

\subsection{11.3 Two parameters or three steps?}\label{sec:11.3}

The fixed-parameter theorem \cite[Theorem 1.2]{Fixed} changes the order of the quantifiers. The two rational parameters $2$ and $1/2$ work for every pair, with the chain allowed to depend on the pair. No single real parameter works. More generally, for $c>\eta$ with $T_c(t)>t$ for every positive $t$, a set $\{c,s\}$ with positive $s$ separates all pairs exactly for $0<s<1$. The hypothesis on $c$ holds for $c\ge2$. For sufficiency we refer to the proof in \cite{Fixed}. Repeated base-$c$ steps amplify separation and fixed fractional-height steps test the boundary of admissibility.

There is a necessary cost. With $k$ fixed step types and length at most $r$, there are at most $1+k+\cdots+k^r$ words and therefore only finitely many binary success patterns. No finite family of patterns distinguishes every positive real. Thus the depth must be unbounded when the parameter set is fixed and finite. A separate chain for each pair also supplies no single formula for the order or the successor of the inputs.

\section{12. Elapsed time as a relative quantity}\label{sec:12}

The common theme of the preceding sections is a rule for comparing paths. Fix a reading $A$ and consider the graph of the differences it assigns. One can observe the numerical value, equality of values, or membership in a set of accepted differences. These three observations admit natural forgetful maps when the numerical system and the acceptance test are supplied. Determining what survives without those extra predicates requires a separate analysis.

\subsection{12.1 A finite observation graph}\label{sec:12.1}

Let a connected undirected graph carry an oriented real label $d(x,y)$ on each edge, antisymmetric under reversal. A reading $a$ with $d(x,y)=a(y)-a(x)$ exists exactly when every cycle has label sum zero. Necessity follows by cancellation. For sufficiency choose a spanning tree, set one vertex to zero, and sum labels along the tree path to each vertex. A nontree edge closes a cycle and its label must agree with the constructed difference. Connectedness gives uniqueness up to a constant. A disconnected graph has one independent origin per component. For the relation between such potentials and least-squares ranking from inconsistent comparisons, see \cite{Ranking}.

If the sum around each fundamental cycle has absolute value at most $\epsilon$, the same tree construction fits every tree edge exactly and every other edge to within $\epsilon$. Conversely a fit within $\epsilon$ on all edges gives error at most $m\epsilon$ around any cycle of length $m$. This provides a finite consistency check without any model-theoretic assumption.

For an infinite graph, pathwise existence of a reading remains much weaker than definability. Tree paths need not have a uniform length bound. A star has diameter two, but even a bound on path length does not ensure that a chosen tree, its labels or addition of labels are definable in the observation language. Even the graph with only the successor edges on $N$ has a canonical numerical reading after its origin is chosen, while ordinary order is unavailable in the pure successor language. This is the same obstruction that appeared in Section~\hyperref[sec:5]{5} for offsets $\{0,2,3\}$.

\subsection{12.2 A statistical reading}\label{sec:12.2}

For a positive finite law $P$ and a statistic $s$ consider $P_t(i)\propto P_i e^{ts_i}$. Fix $i,j$ with $s_i\ne s_j$. Then
\[
A(Q)=\frac{\log(Q_i/Q_j)}{s_i-s_j}
\]

satisfies $A(P_{t+h})-A(P_t)=h$. A likelihood tilt by one is a time step for this reading. If all statistics are equal the orbit is stationary and no such reading exists. If two pairs give different time differences from an observed change of law, the observations cannot come from one tilt in the specified family.

Conversely let $P,Q$ be positive. If a common $h$ satisfies $\log(Q_i/P_i)-\log(Q_j/P_j)=h(s_i-s_j)$ for all pairs including ties, then $\log(Q_i/P_i)-hs_i$ is a constant. Normalization forces $Q=P_h$. This is a direct test for an observed displacement to be an elapsed time.

The scalar $D(P_t\Vert P)$ generally loses the sign of a small displacement as a uniquely readable datum. For a symmetric binary prior and statistic taking values $-1,1$, replacing $t$ by $-t$ interchanges the outcomes and preserves the divergence. The labeled ratio recovers the sign. A different statistical comparison \cite[Theorem 3]{Phase} uses the divergence of a fixed reference phase law $\mu$ from the law $\mu_S$ of a candidate real analytic Abel reading $S$. Under the hypotheses there, $D(\mu\Vert\mu_S)\le\epsilon$ implies $\|S-A\|_{\infty,\mathbb R}\le\sqrt{\epsilon/2}$ for the reference reading $A$. These calculations distinguish reading time from measuring the accuracy of a proposed clock.

\section{13. A classification by the requested output}\label{sec:13}

We end with six separate questions suggested by the arithmetic examples. The numbering is an inventory of tasks and does not indicate a chain of implications.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.23\linewidth-3.68pt\relax}P{\dimexpr 0.31\linewidth-4.96pt\relax}P{\dimexpr 0.46\linewidth-7.36pt\relax}@{}}
\toprule
\textbf{\color{ink}Task} & \textbf{\color{ink}Mathematical test} & \textbf{\color{ink}A separating example or condition}\\ \midrule\endhead
I. Read an index & Is $T(a,t)=x$ uniquely solvable for visited $x$? & An injective row gives a reading despite arbitrary time relabeling\\[2pt]
II. Compare times & Is $t<u$ definable? & On $N$ it gives successor. On an unmarked real order it supplies no unit\\[2pt]
III. Advance the clock & Is $u=t+1$ definable? & Finite offsets with gcd one can give successor without order\\[2pt]
IV. Compose durations & Is $t+u=v$ definable? & A shared row witness gives addition for all offsets in $N$, projection loses it\\[2pt]
V. Recover a transition & Does the next state depend only on the current state? & Successor and compatibility recover it on the visited union\\[2pt]
VI. Recover arithmetic & Are the intended addition and multiplication both definable? & An interpreted field can coexist with failure of time multiplication\\[2pt]
\bottomrule\end{longtable}\endgroup

Four questions bring out the differences between these tasks.

\textbf{Projection.} For arbitrary offsets containing zero, suppose $D_\ell=d\mathbb Z$ for some fixed $\ell$. Does $\Delta$ alone define order within each residue chain \cite[Section 9]{Delays}? Section~\hyperref[sec:4]{4} gives a positive answer for additive monoids. The shared witness in Section~\hyperref[sec:5]{5} is unavailable in the general projected language.

\textbf{Uniformity of formulas.} For monoid delays quantifier rank is already unbounded in a two-generator family. Under what restrictions on general row offsets can the diameter bound be converted into sharp formula complexity, taking account of the cost of recognizing a distinguished shift?

\textbf{Separation and timing.} What extra information about successful words would let one turn the fixed-parameter separation of \cite{Fixed} into a uniform timing rule? Mere pairwise separation and the existence of a definable selection of suitable words have different quantifiers.

\textbf{Qualitative and asymptotic data.} Does the Kneser speed satisfy a differential algebraic equation? Could a quantitative estimate on a family of observed bracket matrices distinguish the growth alternatives in \cite{Growth}? The finite-order decision in \cite{Probes} resolves a different question and cannot by itself decide the long-run alternative.

The initial example measured a path by counting its steps. In an observation language with no arithmetic on columns, even agreement on which step comes next leaves the cost of comparing distant positions unresolved. Keeping track of the witness, the domain of the operation and the permitted length of a test explains why superficially similar clocks can support different arithmetic.

\section{Appendix A. A worked reconstruction with one missing clock mark}

Take the translated-row table of Section~\hyperref[sec:5]{5} with one row for each even offset. The row set has no given order. The time set has no marked points. This example permits a direct proof of the one-parameter upper bound without the general diameter theorem. It realizes the case $d=2$ of \cite[Theorem 5.4(c)]{Table} and illustrates the projection result of \cite[Theorem 6.1]{Delays}.

The relation $L(a,t,u)$ expresses translation by the even offset in row $a$. Its projection gives the two chain orders. In each chain, having no strict predecessor defines its root. There are exactly two roots, externally zero and one. In the unmarked structure the exchange of chains fixes the rows and swaps the inputs at equal depth as well as the corresponding visited states. No parameter-free formula can name the intended first root.

Now name time zero. The other root, hence one, is definable. Define $B(t)$ by $\Delta(0,t)$ and $C(t)$ by $\Delta(1,t)$. These are the two chains. To synchronize them use
\[
J(x,y)\iff\exists a\,(L(a,0,x)\land L(a,1,y)).
\]

Externally $J(2k,2k+1)$ holds for each $k$, and no other pairs occur. Let $D(x,y)$ be the cover relation in the separate chain orders, so $y=x+2$. Successor is now
\[
S(x,y)\iff J(x,y)\ \lor\
\exists z\,[J(z,x)\land D(z,y)].
\]

The two disjuncts respectively treat an even source and an odd source. The full order can be defined by comparing each element’s even representative and breaking ties with $B$ before $C$.

For addition, if $y$ lies on the first chain, choose the row taking zero to $y$ and apply it to $x$. If $y$ lies on the second chain, choose the row taking one to $y$, apply it to $x$ and take one successor. Explicitly,
\[
\begin{aligned}
\operatorname{Add}(x,y,z)\iff{}&
\exists a\,[L(a,0,y)\land L(a,x,z)]\\
&{}\lor\exists a\,\exists w\,[L(a,1,y)\land L(a,x,w)\land S(w,z)].
\end{aligned}
\]

Notice that the two occurrences of $a$ in each clause must be the same. Replacing each occurrence by an independent existential quantifier would allow unrelated offsets. This single syntactic change explains the loss of arithmetic after projection.

\subsection{A.1 Pure order cannot compare arbitrary interval lengths}

For completeness consider the projection for offsets $N$, which is ordinary order. Here is the finite-rank comparison used in \cite[Proposition 7.1]{Table}, with finite parameters as in \cite[Section 5]{Delays}. It is an Ehrenfeucht–Fraïssé argument \cite[Chapter 3]{Libkin}. For a formula with at most $q$ nested quantifiers, choose $n$ so large that the gaps in the two marked pairs $(n,2n)$ and $(n,2n+1)$ have at least $2^q-1$ unmarked elements. If finitely many constants have been named, take $n$ sufficiently far above all of them.

With $r$ quantifier choices left, maintain the same order of marked elements and the following condition on corresponding finite gaps. They have equal size or both have size at least $2^r-1$. The final rays are infinite. In equal gaps copy the relative position. In two long gaps put $b=2^{r-1}-1$. Each gap has at least $2b+1$ positions. If the chosen point leaves fewer than $b$ points on one side, copy that side exactly. Otherwise leave at least $b$ on both sides. On the infinite ray the left distance can be copied exactly. Choices of existing points are matched by the existing correspondence.

At rank zero atomic order and equality agree. Inducting over formulas, the ability to answer a choice on either side preserves every existential assertion of the remaining rank. The two pairs therefore cannot be separated by the candidate formula for doubling. Since addition would give doubling, it too is absent. This example keeps the entire order, including the ability to count each fixed finite distance.

\section{Appendix B. A test of compatibility between readings}

A continuous step-preserving coordinate change $F$ on $\mathbb R$ has $F(t)=t+w(t)$ with continuous one-periodic $w$. Suppose we additionally require a shift $h$ in the source to induce one constant shift in the target. Then $w(t+h)-w(t)$ must be constant. Iteration and boundedness make that constant zero. Thus the entire set of additional increments with this property is exactly the period group of $w$.

If $w$ is nonconstant this group is closed and proper. A sequence of positive periods tending to zero would yield invariance under a dense subgroup and hence constancy. The group has a least positive member $\ell$ and is $\ell\mathbb Z$ by division with remainder. Since one belongs to it, $\ell=1/k$ for a positive integer $k$. For $w(t)=\epsilon\sin(2\pi kt)$ with $0<2\pi k|\epsilon|<1$ every such possibility occurs.

The calculation extends to a quantitative comparison. Put
\[
e_F(h)=\inf_{c\in\mathbb R}\sup_t |F(t+h)-F(t)-c|.
\]

If $M_h,m_h$ are the maximum and minimum of $w(t+h)-w(t)$ over one period, then $e_F(h)=(M_h-m_h)/2$. The best constant is $h+(M_h+m_h)/2$, since the smallest interval centered at the chosen constant must contain both extrema. In the sinusoidal example,
\[
e_F(h)=2|\epsilon|\,|\sin(\pi kh)|.
\]

Small error at one shift need not give small error uniformly in the choice of shift. Even an irrational $h$ has integer multiples $kh$ arbitrarily close to an integer. For different frequencies compare the relative error $e_F(h)/\|w\|_\infty$ so that shrinking permitted amplitude does not account for the observation.

For a fixed continuous periodic $w$, however, a test on \textbf{all} integer multiples of one irrational $h$ recovers the oscillation of $w$ if the prescribed target shift is the source shift. Indeed
\[
\sup_{j\in\mathbb Z}\sup_t |F(t+jh)-F(t)-jh|
=\max w-\min w .
\]

The upper bound is immediate. Choose $t$ at a minimum and approximate a maximizing phase by $t+jh$ modulo one. The resulting equality uses density and continuity, with no quantitative bound on the first $j$ that comes close. The period criterion, optimal constant and oscillation formula are the exact single-step counterparts of \cite[Theorems 4.1 and 4.2]{Quotients}. There the periodic term arises as a limit for distinct bases. Here it is the discrepancy between two readings of the same step.

\clearpage
\section{Appendix C. Three observations of the same orbit}

Let $f(x)=bx$ on positive reals with $b>1$ and $x_0=1$.

\begin{enumerate}
\item In the state language containing $f$ and a seed, all individual points $b^n$ are terms. A term for each point need not give one formula recognizing the entire orbit.
\item In the table with one bijective row $n\mapsto b^n$ onto its visited states and no other structure, the inverse reading is available. An arbitrary permutation of time accompanied by the same relabeling of states preserves the table.
\item In the table additionally naming the update on those states, the formula $f(T(n))=T(u)$ defines successor. Transporting the structure to the time sort gives precisely a successor structure if no other symbols were added. It still lacks ordinary order by the finite-offset case of Section~\hyperref[sec:5]{5}, since the table with offsets $\{0,1\}$ defines successor but fails to define order.
\end{enumerate}

If one supplies the operation of multiplication on the visited states instead, $T(n)T(m)=T(u)$ defines addition of indices. This toy example isolates the contribution of each operation without invoking analytic regularity or asymptotic estimates. It also explains why the description “the orbit is known” is insufficient until the operations permitted on its values have been specified.

\clearpage
\section{Guide to the results used}

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.16\linewidth-2.56pt\relax}P{\dimexpr 0.31\linewidth-4.96pt\relax}P{\dimexpr 0.53\linewidth-8.48pt\relax}@{}}
\toprule
\textbf{\color{ink}Section} & \textbf{\color{ink}Argument given here} & \textbf{\color{ink}Result used by reference}\\ \midrule\endhead
4 & Cone counts recover chain order & Optimal quantifier rank \cite{Delays}\\[2pt]
5.1–5.2 & Fixed shifts and the chain-exchange lower bound & Diameter criterion and general parameter upper bound \cite{Table}\\[2pt]
5.3 and Appendix A & Loss of addition and explicit recovery for two chains & Elimination of row and state quantifiers on time \cite{Table}\\[2pt]
6–6.1 & Products of exponents and the ratio graph & Affine multiplication criterion \cite{Affine}\\[2pt]
7 & Conjugacy obstruction & Reduction to words \cite{Named}, freeness \cite{Free}, variable-base arithmetic \cite{Abel,Integers} and dense-base recovery \cite{Arithmetic}\\[2pt]
8.1 & Affine uniqueness and periodic freedom & Walker’s smooth reading \cite{Walker} and its distinction from the Kneser reading \cite{Integers}\\[2pt]
9 & Speed ratios and the dimension bound & Height classification \cite{Pairs,Heights}, normalization \cite{Rigidity}, relations \cite{Relations}, generic growth \cite{KK,KKM}, height growth \cite{Growth}, bracket criterion \cite{Lyakhov} and Gram matrix recovery \cite{Probes}\\[2pt]
10 & Translation identity and rational-boundary contradiction & Rigidity \cite{Differences}, unit \cite{Unit}, field interpretation \cite{Field}, boundary rank \cite{Boundary}, equivalent tests \cite{Blocks} and smooth examples \cite{Boundary,Blocks,Transitions}\\[2pt]
11.1 and Appendix B & Interval argument for \mbox{$M=\mathbb R$}, tail error and single-step formulas & Exclusion of eventually constant increments for nonzero shifts and existence of the periodic term \cite{Quotients}, stopped logarithmic estimates \cite{Justus}\\[2pt]
11.2–11.3 & Failure at depth two, three steps for $1<x<y\le\eta$ and the cost of fixed parameters & Threshold estimates \cite{Abel}, general separation \cite{Congruences}, weak closure \cite{Weak} and sufficiency for $0<s<1$ \cite{Fixed}\\[2pt]
12 & Cycle sums and the likelihood-ratio reading & Uniform calibration by relative entropy \cite{Phase}\\[2pt]
\bottomrule\end{longtable}\endgroup

For the continuous problem, \cite{Abel} fixes the analytic branch. The integer-pair result \cite{Pairs} enters the interpretation of the dimension test for Kneser fields. The general observation protocol \cite{Probes} applies beyond that specialization. The theorems about real heights \cite{Heights} and growth of integer-height families \cite{Growth} constrain different variables. The negative multiplication theorem \cite{Boundary} concerns a transition with a specified ambient language. The two-parameter result \cite{Fixed} concerns successful evaluation in a partial algebra. Neither result is used to prove the other.

\section{AI assistance}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to plan, draft and revise this survey, compare earlier manuscripts, develop and check illustrative arguments and examples, investigate prior work, verify citations and phase notation, and prepare and check the LaTeX source and PDF. Claude Opus 5.6 provided AI review of successive drafts, checked mathematical arguments against cited papers and suggested the threshold-based proof in Section 11.2 following the cited separation theorem.

\begingroup\small\needspace{8\baselineskip}\phantomsection\pdfbookmark[1]{References}{refsection}

\endgroup
\end{document}